\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,microtype}
\usepackage[colorlinks=true,linkcolor=black,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\LT}{\operatorname{LT}}
\title{Column addition increases the number of Latin tableaux}
\author{Daniel Cahill\\\small Independent researcher, Ireland}
\date{Private manuscript for review --- 31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
Daugherty, Fahnestock, Huxtable, Larson, Al Munayes and Peacock conjectured that incrementing every part of a partition, with the option of adjoining a final part of size one, cannot decrease the number of Latin tableaux of conjugate type. We construct an injection of the original set of tableaux into the enlarged set. The injection first adjoins a column of temporary ones and increases the old symbols. Alternating two-colour exchanges then replace the temporary first-column entries in a prescribed order. Each exchange can be reversed using reachability in the current array alone. The result holds for every finite partition, including the empty partition, and proves Conjecture 6.2 in both of its cases. A companion Lean 4 proof verifies the unrestricted fixed-cell cardinal inequality and the conjugate multiplicities.
\end{abstract}
\noindent\textbf{Keywords.} Latin tableaux; partitions; alternating paths; injective counting; formal verification.\\
\textbf{MSC 2020.} 05B15, 05A17, 05C15, 03B35.

\section{Statement}
Let $\mu=(\mu_1,\ldots,\mu_r)$ be a partition, with $\mu_1\ge\cdots\ge\mu_r\ge1$. Its conjugate has $\mu'_x=\#\{j:\mu_j\ge x\}$. A Latin tableau of shape $\mu$ and type $\mu'$ is a filling of the fixed left-aligned cells with no repeated entry in any row or column and with $\mu'_x$ occurrences of symbol $x$. Equivalently, each row $j$ is a permutation of $\{1,\ldots,\mu_j\}$ and the columns have distinct entries \cite[Definition 2.5]{DFH}. Indeed, these row permutations give the indicated multiplicities; conversely induct on $x$, since the shorter rows are already full of smaller symbols and every remaining row must contain $x$ to achieve its multiplicity. We count the full fillings, without quotienting by relabelling or row/column permutations, and denote their number by $\LT(\mu)$.

The existence problem for Latin tableaux and its relation to wide partitions were introduced by Chow, Fan, Goemans and Vondr\'ak \cite{CFGV}. In particular, adding a column of height at most $r+1$ to a wide partition preserves wideness. This existence condition is distinct from a comparison of the numbers of tableaux. Daugherty et al. established several operations for which the counts are monotone, including a one-box increase in the first row \cite[Proposition 5.5]{DFH}. Their Conjecture 6.2 asks for the following unrestricted column-addition inequality.

\begin{theorem}\label{thm:main}
Let $\mu$ be a finite partition with $r=\mu'_1$, and let $k$ be an integer with $r\le k\le r+1$. With componentwise addition, padding the shorter partition by zeroes, set $\lambda=\mu+(1)^k$. Then
\[
 \LT(\lambda)\ge\LT(\mu).
\]
\end{theorem}
No separate wideness or nonemptiness hypothesis is required. If $\mu$ admits no Latin tableau, the assertion is immediate. The case $r=0$ is also immediate: $k=0$ gives the empty shape and $k=1$ the one-cell shape. For the proof assume that $r\ge1$ and fix a tableau of the original shape. We first construct the injection for $k=r$ and then append a bottom row in the other case.

\section{A reversible two-colour construction}
The first column of the original tableau, restricted to rows $i,i+1,\ldots,r$, consists of $r-i+1$ distinct positive integers, all at most $\mu_i$. Consequently
\begin{equation}\label{eq:size}
 \mu_i\ge r-i+1\qquad (1\le i\le r).
\end{equation}
Prescribe the new first-column symbol in row $i$ to be
\[
 c_i=r-i+2.
\]
These symbols are distinct and at least two. Every enlarged row $j\le i$ has length at least $\mu_i+1\ge c_i$.

Label the new first column by $0$, leaving the old column numbers $1,2,\ldots$ unchanged. Increase every old symbol by one. Fill column $0$ entirely with symbol $1$. All rows now contain their prescribed intervals exactly once, and all columns other than $0$ have distinct entries. Only column $0$ is temporarily improper.

Fix this first column from top to bottom. Immediately before step $i$ assume that the following hold:
\begin{enumerate}
 \item every row $j$ is a permutation of $\{1,\ldots,\mu_j+1\}$;
 \item all columns numbered $q\ge1$ have distinct entries;
 \item column $0$ contains $c_j$ for $j<i$, and $1$ for $j\ge i$.
\end{enumerate}
Initialization gives these conditions. Write $c=c_i$. Among rows numbered at most $i$, form a directed relation $R$ by declaring $j\mathrel R h$ if some column $q\ge1$ contains $c$ in row $j$ and $1$ in row $h$. Both cells must exist. Let $S$ be the set of rows reachable from $i$ along these arrows, including $i$ itself.

The operation at step $i$ transposes symbols $1$ and $c$ in every row of $S$, including column $0$. This is an alternating two-colour exchange, expressed in terms of row reachability rather than a choice of path. Such transpositions are standard in edge-colouring arguments; the point here is that the particular exchange is reversible without auxiliary information.

\begin{lemma}\label{lem:proper}
The operation preserves the first two conditions and replaces the first-column prescription by the prescription for step $i+1$.
\end{lemma}
\begin{proof}
Every affected row $j\le i$ supports both symbols by \eqref{eq:size}; transposing the pair preserves its permutation. In column $0$, row $i$ changes its $1$ to $c_i$. Earlier first-column entries are neither $1$ nor $c_i$, and later rows cannot be reached. Hence only the intended first-column entry changes.

For a column $q\ge1$, two affected entries both undergo the same transposition, and two unaffected entries both stay fixed. Thus only a collision of an affected and an unaffected row needs consideration.

First suppose an entry $c$ in a reached row $j$ becomes $1$. If there was another $1$ in that column, its row $h$ must be strictly less than $i$, since rows $i,\ldots,r$ still have $1$ in column $0$ before the step. The arrow $j\mathrel R h$ shows that $h$ is reached, so its $1$ becomes $c$ as well. This excludes an unaffected collision.

Now suppose an entry $1$ in a reached row $h$ becomes $c$. Here $h\ne i$, because row $i$ had its only $1$ in column $0$. Choose a path reaching $h$. Its last arrow comes from a reached row $j$ whose $c$ shares a positive-numbered column with the $1$ in row $h$. Because row $h$ contains its $1$ uniquely, this must be the same column $q$. Its old $c$ at $j$ is changed to $1$, and no other row could have contained the old $c$ in that column. Again an unaffected collision is impossible. All entries whose values are not $1$ or $c$ remain fixed, proving the column condition.
\end{proof}

\begin{lemma}\label{lem:reverse}
The original array before step $i$ is determined uniquely by the array after step $i$ and the index $i$.
\end{lemma}
\begin{proof}
In the resulting array define the relation $R'$ on rows at most $i$ using the two colours in reverse roles: $j\mathrel {R'}h$ if a column $q\ge1$ contains $1$ in row $j$ and $c$ in row $h$. Let $S'$ consist of the rows reachable from $i$ under $R'$.

For $j,h\in S$, the truth of $j\mathrel {R'}h$ is exactly the truth of $j\mathrel Rh$ in the old array: both rows underwent the transposition. Every original reaching path stays within $S$, so $S\subseteq S'$. Conversely, an $R'$ arrow cannot go from a row $j\in S$ to a row $h\notin S$. Such an arrow would require the original colour $c$ in both rows in the same column: the new $1$ in $j$ came from $c$, and the new $c$ in the unchanged row $h$ was already $c$. This contradicts the old column distinctness. It follows by induction on a reaching path that $S'\subseteq S$. Therefore $S'=S$.

We can thus recover exactly the set of affected rows using only the new array and $i$. Transposing $1$ and $c$ again in that set reverses the complete operation, including the cell $(i,0)$.
\end{proof}

\begin{proof}[Proof of Theorem \ref{thm:main}]
After step $r$, all rows and all right-hand columns are valid by Lemma \ref{lem:proper}. Column $0$ now has entries $r+1,r,\ldots,2$, which are distinct. Hence the final array is a Latin tableau of shape $\mu+(1)^r$.

Lemma \ref{lem:reverse} allows us to reverse all $r$ steps in descending order. We recover the initialized array, delete column $0$, and decrease every remaining symbol by one, recovering the exact input tableau. This proves an injection on the set of actual tableaux. Consequently $\LT(\mu+(1)^r)\ge\LT(\mu)$.

For $k=r+1$, append a final row of length one and fill its cell with $1$. The constructed first column contains no $1$, so this is a valid tableau of $\mu+(1)^{r+1}$. This extra operation is injective, since deletion of the last row recovers the first output. The two values of $k$ exhaust the original conjecture.
\end{proof}

\paragraph{Example.} Even the Latin square of order two has no transversal, so simply moving one old entry per row to the new column while demanding distinct old columns and symbols would not always work. In this example the reachable-row exchange gives
\[
 \begin{array}{cc}1&2\\2&1\end{array}
 \;\longmapsto\;
 \begin{array}{|c|cc}\hline 1&2&3\\1&3&2\\\hline\end{array}
 \;\xrightarrow{c_1=3}\;
 \begin{array}{|c|cc}\hline 3&2&1\\1&3&2\\\hline\end{array}
 \;\xrightarrow{c_2=2}\;
 \begin{array}{|c|cc}\hline 3&1&2\\2&3&1\\\hline\end{array}.
\]
The second exchange reaches both rows. A final one-cell row containing $1$ may then be added, if required. The construction uses no transversal existence assumption.

\clearpage
\section{Scope and formal verification}
The proof resolves precisely Conjecture 6.2 of \cite{DFH}; it neither assumes nor proves the full wide partition conjecture. The separate Conjectures 6.1 and 6.3 are not claimed here. The construction works without enumerative or asymptotic restrictions and uses no search over tableau counts.

The accompanying Lean 4 project represents each row of length $m$ as a function on $\mathrm{Fin}(m)$ with values in $\mathrm{Fin}(m)$, encoding actual symbols by one less than their displayed integer. Both row bijectivity and column distinctness refer to fixed cells. A padded array with zeroes outside the shape supports the construction, and the equivalence with the literal row-permutation definition is verified. For each positive symbol the cardinality of its set of cells is proved equal to the number of rows long enough to contain it, i.e. its conjugate multiplicity. The final theorem \texttt{LatinColumn.conjecture6\_2\_original} quantifies over every finite nonincreasing positive row sequence and every $k$ between $r$ and $r+1$. The proof uses reflexive-transitive reachability directly, as in Lemmas \ref{lem:proper} and \ref{lem:reverse}.

\smallskip
\begin{center}
\begin{tabular}{@{}ll@{}}
\toprule
Mathematical step & Lean declaration (namespace LatinColumn)\\
\midrule
Staircase bound & \texttt{row\_lower}\\
Column properness & \texttt{flip\_right}\\
Reconstruction & \texttt{reach\_flip\_iff}, \texttt{flip\_reverse}\\
All-row injection & \texttt{expandTableau\_injective}\\
Optional bottom row & \texttt{expandExtra\_injective}\\
Literal count and multiplicity & \texttt{literal\_iff\_valid}, \texttt{conjugate\_type}\\
Original statement & \texttt{conjecture6\_2\_original}\\
\bottomrule
\end{tabular}
\end{center}
The project is pinned to official Lean 4.19.0 and Mathlib revision \texttt{c44e0c8ee63c}. The reproduction archive includes implementation sources, dependency pins, clean-build instructions and the axiom audit; it requires no numerical certificate or external oracle.

\medskip\noindent\textbf{AI-use disclosure.} AI assistance was used extensively to develop the proof, manuscript and formal verification. This private manuscript is provided for author review; it does not represent publication, peer review or a claim of absolute priority.

\end{document}